\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[a4paper,textwidth=151mm,textheight=235mm,headsep=6mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor,tikz}
\definecolor{ink}{RGB}{19,68,95}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A triangle counterexample to Meckes's conjecture on magnitude},
  pdfauthor={Contributed by Keiho Matsumoto}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Mag}{\operatorname{Mag}}
\newcommand{\dd}{\,d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sph}{S^{d-1}}
\newcommand{\sig}{\sigma}
\newcommand{\half}{\tfrac12}
\title[A triangle counterexample to Meckes's conjecture]{A triangle counterexample to Meckes's\\ conjecture on magnitude}
\author{Contributed by Keiho Matsumoto}
\date{December 31, 2026}
\thanks{\textit{Contributor's note.} Keiho Matsumoto asked for a counterexample to
Meckes's conjecture to be written up. OpenAI's Codex developed
the arguments presented here, searched the literature, and wrote and revised the manuscript.
\href{https://orcid.org/0000-0002-3547-0454}{ORCID 0000-0002-3547-0454}.}
\begin{document}
\begin{abstract}
Meckes conjectured that the right derivative at zero of the magnitude
of a scaled Euclidean convex body equals half its first intrinsic volume.
For the filled equilateral triangle of side one we bound the derivative
above by $1-(\log 3)/4$, strictly below the predicted $3/4$.
More generally, we show that equality holds exactly for ellipsoids in
their affine hulls. The proof compares the first two moments of signed
measures under projection onto lines with the moments of equal masses
at the two endpoints of each projected interval.
\end{abstract}
\maketitle

\section{The conjecture and the counterexample}

For a nonempty compact set $K$ in Euclidean space, write
$\mu_K(t)=\Mag(tK)$ for its magnitude at scale $t>0$ and put $\mu_K(0)=1$.
For a segment of length $L$ one has $\mu_K(t)=1+tL/2$.
Meckes proved a polynomial upper bound for convex bodies whose
constant and linear terms are $1+tV_1(K)/2$, where $V_1$ is the first
intrinsic volume. He conjectured that this bound is always sharp to
first order \cite[Theorem~1 and Conjecture~5]{M}.
Already a triangle gives a strict gap.

\begin{theorem}\label{thm:main}
Let $K$ be a nonempty compact convex set in a finite-dimensional
Euclidean space. Then
\[
 \mu'_K(0+)\le \half V_1(K),
\]
with equality if and only if $K$ is a filled ellipsoid in its affine
hull, including a segment or a point. For the filled equilateral
triangle $T$ of side length one,
\begin{equation}\label{eq:triangle}
 \frac23\le \mu'_T(0+) \le 1-\frac{\log 3}{4}
 <\frac34=\half V_1(T).
\end{equation}
\end{theorem}

This also disproves the general assertion in \cite[Conjecture~1.7]{HT}.
Indeed, Euclidean spaces are hypermetric, and in the normalization of
that paper their first Holmes--Thompson intrinsic volume is $2V_1$.

The argument starts from the first variation formula of Pendyala
\cite[Theorem~3.1]{P}, which identifies $\mu'_K(0+)$ with the maximal
signed distance energy $M(K)$. Roff and Willerton
\cite[Conjecture~6.3 and Remark~6.4]{RW} relate this formula to
Meckes's question and report his upper bound for $M(K)$. Finch
\cite[Proposition~3.4 and Appendix~A.8]{F} proves the width bound
by projection. Carando, Galicer and Pinasco \cite[Theorem~2.1]{CGP}
compute the energy of ellipsoids.

Our contribution is to retain the error in the projection bound and
test it against linear and quadratic functions. This gives the explicit
gap in \eqref{eq:triangle} and the converse to the ellipsoid equality.
The tests apply to maximizing sequences even if their total variations
are unbounded.

\section{The projection identity}

Work in the affine hull of $K$, identified with $\R^d$.
The case of a point is immediate, so assume $d\ge1$.
Write $\sig$ for uniform probability measure on $\sph$ and set
\[
 c_d=\left(\int_{\sph}|u_1|\dd\sig(u)\right)^{-1}
     =\frac{d\omega_d}{2\omega_{d-1}},
\]
where $\omega_j$ is the volume of the unit $j$-ball.
For $u\in\sph$ write $[a(u),b(u)]$ for the projection of $K$ by
$x\mapsto\ip{u}{x}$. Denote its width by $w=b-a$ and its midpoint by
$m=(a+b)/2$. Rotation invariance and Kubota's formula
\cite[(2)]{M} give
\begin{equation}\label{eq:normalization}
 \|z\|=c_d\int_{\sph}|\ip{u}{z}|\dd\sig(u),\qquad
 V_1(K)=c_d\int_{\sph}w(u)\dd\sig(u).
\end{equation}

Let $\nu$ range over real finite signed Borel measures on $K$ of
total mass one. Put
\[
 I(\nu)=\iint\|x-y\|\dd\nu(x)\dd\nu(y),\qquad
 M(K)=\sup_\nu I(\nu).
\]
Write $F_u(s)=\nu\{x:\ip{u}{x}\le s\}$ and $G_u(s)=F_u(s)-\half$
on $[a(u),b(u)]$. For each direction set
$D_\nu(u)=\int_a^b G_u(s)^2\dd s$.

\begin{lemma}\label{lem:deficit}
For every such $\nu$,
\begin{equation}\label{eq:deficit}
 \half V_1(K)-I(\nu)=2c_d\int_{\sph}D_\nu(u)\dd\sig(u).
\end{equation}
In particular $M(K)$ is finite.
\end{lemma}
\begin{proof}
For $r,q\in[a,b]$ the distance $|r-q|$ is the integral over $s$ of
$\mathbf1_{\{r\le s<q\}}+\mathbf1_{\{q\le s<r\}}$. Integrating against
two copies of the projected measure yields
\[
 2\int_a^b F_u(s)(1-F_u(s))\dd s
 =\frac{w(u)}2-2D_\nu(u).
\]
This completion of the square works for all real values of $F_u$.
All integrals are absolutely convergent for each fixed $\nu$.
Now average using \eqref{eq:normalization}.
\end{proof}

\subsection*{Passage to magnitude}
For clarity, here is a finite-matrix proof of the case of
\cite[Theorem~3.1]{P} used below. The Euclidean variational definition
\cite[(1)]{M} gives
\[
 \mu_K(t)^{-1}=\inf_{\nu\ \mathrm{atomic}}
 \iint e^{-t\|x-y\|}\dd\nu(x)\dd\nu(y),
\]
where the infimum runs over finitely supported signed measures of mass one.
Such measures suffice for $M(K)$ as well. Indeed, moving the signed
mass of each cell of a finite Borel partition of mesh $\delta$ to one
of its points changes the energy by at most $2\delta\|\nu\|_{\rm TV}^2$.

Set $M=M(K)$. On any finite list $x_1,\ldots,x_n\in K$ the matrix
$A=(M-\|x_i-x_j\|)_{ij}$ is positive semidefinite. Indeed, for a
real vector with nonzero sum this follows by normalizing the vector
to have sum one and applying the definition of $M$. For vectors of
sum zero it follows by continuity. By the Schur product theorem,
the entrywise exponential $(e^{tA_{ij}})_{ij}$ minus the all-ones matrix
is positive semidefinite, as seen by expanding the exponential.
Consequently the infimum above is at least $e^{-tM}$, so
$\mu_K(t)\le e^{tM}$. In the other direction each fixed atomic $\nu$
gives $\mu_K(t)\ge (1-tI(\nu)+O_\nu(t^2))^{-1}$. Taking the lower
limit of the difference quotient first and the supremum over $\nu$
second proves
\begin{equation}\label{eq:variation}
 \mu'_K(0+)=M(K).
\end{equation}

\section{The first moment and the triangle}

The measure placing mass $1/2$ at each endpoint of $[a,b]$ has
distribution function $1/2$ in the interior. For any $C^1$ function $f$
on that interval, integration of $f(r)=f(b)-\int_r^b f'(s)\dd s$
therefore gives
\begin{equation}\label{eq:test}
 \int_K f(\ip{u}{x})\dd\nu(x)-\frac{f(a)+f(b)}2
 =-\int_a^b f'(s)G_u(s)\dd s.
\end{equation}
Write $z_\nu=\int_K x\dd\nu(x)$. With $f(s)=s$, Cauchy--Schwarz yields
\[
 |\ip{u}{z_\nu}-m(u)|^2\le w(u)D_\nu(u).
\]
Thus a single vector has to approximate all the projected midpoints.
By \eqref{eq:deficit} and \eqref{eq:variation},
\begin{equation}\label{eq:linear}
 \half V_1(K)-\mu'_K(0+)\ \ge\
 2c_d\inf_{z\in\R^d}\int_{\sph}
 \frac{(\ip{u}{z}-m(u))^2}{w(u)}\dd\sig(u).
\end{equation}

\subsection*{An explicit gap}
For the triangle $T$ take the vertices
\[
 (-1/2,-\sqrt3/6),\quad (1/2,-\sqrt3/6),\quad (0,\sqrt3/3).
\]
The objective in \eqref{eq:linear} is convex and invariant under the
rotation through $2\pi/3$. Averaging the three rotations of any $z$
shows that $z=0$ minimizes it. Put $u=(\cos\theta,\sin\theta)$.
On $|\theta|\le\pi/6$ the first two vertices give the extrema, so
\[
 w=\cos\theta,\qquad m=-\frac{\sqrt3}{6}\sin\theta .
\]
\begin{center}
\begin{minipage}{.49\linewidth}
\centering
\begin{tikzpicture}[x=3.45cm,y=3.45cm,>=stealth,font=\small]
  \definecolor{offset}{RGB}{164,63,29}
  \coordinate (A) at (210-24:{1/sqrt(3)});
  \coordinate (B) at (330-24:{1/sqrt(3)});
  \coordinate (C) at (90-24:{1/sqrt(3)});
  \coordinate (O) at (0,0);
  \coordinate (D) at (0,-.74);
  \coordinate (M) at ({-sqrt(3)*sin(24)/6},-.74);
  \draw[ink,fill=ink!7,line width=.7pt] (A)--(B)--(C)--cycle;
  \draw[->,ink!75] (-.79,-.74)--(.67,-.74) node[right] {$u$};
  \foreach \p in {A,B,C,O}{
    \draw[densely dashed,ink!60,thin] (\p)--(\p|-D);
    \fill[ink] (\p) circle (1.25pt);
  }
  \draw[ink,line width=1.4pt] (A|-D)--(B|-D);
  \draw[offset,line width=2.1pt] (M)--(D);
  \node[above right,ink] at (O) {$O$};
  \foreach \p/\l in {A/a,B/b}{
    \draw[ink] (\p|-D) ++(0,.027)--++(0,-.054) node[below] {$\l$};
  }
  \fill[offset] (M) circle (1.6pt) node[below left] {$m$};
  \fill[ink] (D) circle (1.6pt) node[below right] {$0$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.48\linewidth}
\small
\textbf{Figure 1.} The triangle in coordinates with the projection
direction horizontal, at $\theta=24^\circ$. The centroid $O$ projects
to $0$. Its displacement from the midpoint $m$ of $[a,b]$ contributes
$m^2/w$ to the integrand in \eqref{eq:linear} at the minimizing vector.
\end{minipage}
\end{center}
Both $w$ and $m^2$ have period $\pi/3$ by rotation symmetry and
reversal of direction. As $c_2=\pi/2$ and $d\sig=d\theta/(2\pi)$,
\eqref{eq:normalization} gives $V_1(T)=3/2$. Using the six identical
sectors in \eqref{eq:linear} gives
\[
 \begin{aligned}
 \frac34-\mu'_T(0+)
 &\ge \pi\cdot\frac6{2\pi}\int_{-\pi/6}^{\pi/6}
             \frac{\sin^2\theta}{12\cos\theta}\dd\theta\\
 &=\frac14\big[\log(\sec\theta+\tan\theta)-\sin\theta\big]_{-\pi/6}^{\pi/6}
 =\frac{\log 3-1}{4}.
 \end{aligned}
\]
This is positive since $3>e$. Mass $1/3$ at each vertex gives the
lower bound in \eqref{eq:triangle}.

\newpage
\section{The equality case}

Suppose $\mu'_K(0+)=V_1(K)/2$. Choose mass-one signed measures
$\nu_j$ with $I(\nu_j)\to M(K)$. By \eqref{eq:deficit} and
\eqref{eq:variation}, $\int D_{\nu_j}\dd\sig\to0$. As $w$ is bounded,
the first moment estimate shows that $u\mapsto\ip{u}{z_{\nu_j}}$
converges to $m$ in $L^2(\sig)$. Restrictions of linear functions form
a closed finite-dimensional subspace. Thus $m(u)=\ip{u}{z}$ for some
$z$, first almost everywhere and then everywhere by continuity and
full support of $\sig$.

Translate $K$ and the measures by $-z$. Their projected intervals are
now $[-h(u),h(u)]$, where $h$ is the support function of the translated
body. In particular $K$ is now centrally symmetric. For the translated
measures set $Q_j=\int_K xx^{\mathsf T}\dd\nu_j(x)$. Apply
\eqref{eq:test} with $f(s)=s^2$ to obtain
\[
 \big|u^{\mathsf T}Q_j u-h(u)^2\big|^2
 \le \left(\int_{-h(u)}^{h(u)}4s^2\dd s\right)D_{\nu_j}(u)
 =\frac83 h(u)^3D_{\nu_j}(u).
\]
The translation leaves $D_{\nu_j}(u)$ unchanged. Since $h$ is bounded,
$h^2$ is an $L^2(\sig)$ limit of quadratic forms on the sphere. Again
by finite dimensionality and continuity there is a symmetric matrix
$Q$ such that $h(u)^2=u^{\mathsf T}Qu$ everywhere. Every width in
the affine hull is positive, so $Q$ is positive definite. The ellipsoid
$Q^{1/2}B_2^d$ has support function $h$, hence equals the translated $K$.

Conversely, write a centered ellipsoid as $AB_2^d$ with $A$ symmetric
positive definite. The ellipsoid formula of Carando, Galicer and Pinasco
\cite[Theorem~2.1 and (6), with $p=1$]{CGP} gives
\[
 M(AB_2^d)=M([-1,1])\,c_d\int_{\sph}\|Au\|\dd\sig(u).
\]
Indeed, their $(c_1^{(d)})^{-1}$ is our $c_d$. The interval has energy
$1$ by Lemma~\ref{lem:deficit} and equal masses at its endpoints.
Since the width is $2\|Au\|$, \eqref{eq:normalization} and
\eqref{eq:variation} give the asserted equality, completing the proof
of Theorem~\ref{thm:main}.\hfill$\square$

\subsection*{Smooth symmetric counterexamples}
The first moment test alone gives no gap for a centrally symmetric
body. The second moment test shows, for instance, that
$K=\{x\in\R^d:\sum_i x_i^4\le1\}$ satisfies strict inequality in
every dimension $d\ge2$. This body is strictly convex with smooth
boundary. If it were an ellipsoid, invariance under coordinate sign
changes and permutations would force $Q$ to be a scalar matrix.
But its radii in the directions $e_1$ and $(e_1+e_2)/\sqrt2$ are
$1$ and $2^{1/4}$, respectively. Here the distance is still Euclidean.

\end{document}